\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Optimal Generator Bounds}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Optimal Generator Bounds for Algebraic Generation},
  pdfsubject={Generator cost at maximal length for multilinear identity systems},
  pdfkeywords={Generator bounds, length of algebras, multilinear identities, triangular degeneration, alternating tensors}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\DeclareMathOperator{\rank}{rank}

\newcommand{\R}{\mathcal R}
\newcommand{\LL}{\Lambda}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\eps}{\varepsilon}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Optimal Generator Bounds for Algebraic Generation}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let \(S\) generate a finite-dimensional algebra by multilinear operations
of arities between two and \(r\). Its generation length is the least \(d\) for which
words with at most \(d\) inputs from \(S\) span the algebra.
Within a class defined by multilinear identities, fix a bound \(B\)
on the codimension of \(S\). How small can \(\dim S\) be while still
attaining the largest possible length? We prove that the worst case
over identity systems is \(\sqrt{2(r-1)B}+O_r(1)\), uniformly over fields.
We give the exact integer bound in characteristic zero and in
characteristic greater than \(r\). For each fixed system the cost is
\(o(\sqrt B)\). This improvement can be arbitrarily slow, even with
one binary product and a prescribed exponential rate below the maximum.
The same integral identities and exceptional budgets work over every
field. At the maximal rate, one generator suffices at every budget. The upper bounds use a triangular
degeneration and a count of weights. The lower bounds use determinant
maps and integral alternations that remain effective in small characteristic.
\end{abstract}


\section{Introduction}
If a generating space has codimension one in a binary algebra,
some product of two generators must lie outside it. Thus the length
is two. One generator suffices in the algebra with basis \(x,z\) and
sole nonzero product \(xx=z\). Now impose \(uv+vu=0\) in characteristic
different from two. The maximal length is still two, witnessed by
\(xy=-yx=z\) on a basis \(x,y,z\) with all other products zero.
One generator no longer suffices, since all squares vanish.
How many generators can be indispensable at a given codimension?

\subsection{The quantity being minimized}
Fix a field \(K\) and a finite signature of multilinear operations on
\(K\)-vector spaces. All arities lie in \(\{2,\ldots,r\}\), \(r\ge2\).
An identity system \(\R\) is a possibly infinite list of linear
combinations of words set equal to zero. In each identity the same
\(d\ge2\) distinct variables occur once each in every term. Words are
ordered rooted trees with operation labels at internal vertices.
A \emph{shape} retains their order and labels and forgets the names
of the leaf variables. The degree counts leaves, including repeated
uses of an input. We use no words of degree zero, even in a unital algebra.

For a nonzero finite-dimensional model \(A\) of \(\R\) generated by
a subspace \(S\), let \(L(A,S)\) be the least \(j\) for which the words
of degree at most \(j\) on \(S\) span \(A\). Call \(\dim A-\dim S\)
the \emph{excess}. For integers \(B\ge0\) define
\begin{align*}
 M(B)&=\max\{L(A,S):\dim A-\dim S\le B\},\\
 k(B)&=\min\{\dim S:\dim A-\dim S\le B,\ L(A,S)=M(B)\}.
\end{align*}
Both \(A\) and \(S\) may vary. We write \(k_{\R,K}\) when the dependence
on the system and field matters. Section~\ref{sec:models} proves attainment
and the existence of the rate \(\sigma=\lim_{B\to\infty}F(B)/B\),
where \(F(B)=\log_2 M(B)\).

\subsection{Three results}
Let \(s_{r,K}(B)\) be the supremum of \(k_{\R,K}(B)\) over the indicated
systems and signatures. Put \(q=r-1\), \(b_r(1)=0\), and for \(k\ge2\)
set
\begin{equation}\label{eq:threshold}
 m=\left\lceil\frac{k-1}{q}\right\rceil,\qquad
 b_r(k)=1+\sum_{a=1}^{m-1}(k-qa),\qquad
 K_r(B)=\max\{k\ge1:b_r(k)\le B\}.
\end{equation}
One can read \(b_r(k)\) as a dimension count. Start at \(k\), subtract
\(q\) at each step without going below one, and sum the dimensions
reached after each step up to and including the first one-dimensional
space. Thus \(b_4(8)=5+2+1=8\).

\begin{theorem}[Uniform generator bound]\label{thm:uniform}
For every field and every \(B\ge1\),
\[
 1+q\left\lfloor\frac{\sqrt{9+8B/q}-3}{2}\right\rfloor
 \ \le\ s_{r,K}(B)\ \le\ K_r(B).
\]
Consequently \(s_{r,K}(B)=\sqrt{2(r-1)B}+O_r(1)\), with error
independent of \(K\). In characteristic zero or characteristic
greater than \(r\), one has \(s_{r,K}(B)=K_r(B)\).
The lower bounds can be witnessed by finite systems with integer
coefficients, chosen for the budget.
\end{theorem}

For \(r=2\) put \(d=\lfloor(1+\sqrt{1+8B})/2\rfloor\).
Then \(b_2(k)=\binom{k}{2}\) and \(K_2(B)=d\). The bounds give
\(d-1\le s_{2,K}(B)\le d\) over every field and equality with \(d\)
outside characteristic two. Example~\ref{ex:swap} shows that the upper
bound need not be attained in characteristic two. For every \(r\),
\(s_{r,K}(0)=1\).

\begin{theorem}[Fixed systems]\label{thm:fixed}
For every fixed field, finite signature and fixed list of multilinear
identities, finite or infinite,
\[
                         k(B)=o(\sqrt B).
\]
\end{theorem}

\begin{theorem}[Arbitrarily slow improvement]\label{thm:slow}
Fix \(0\le\rho<1\) and a nonnegative sequence \(\eta(B)\to0\).
There is one countable system of integral multilinear identities in
one binary product, and a sequence \(B_i\to\infty\), such that over
every field
\[
 \sigma=\rho,\qquad k(B_i)\ge\eta(B_i)\sqrt{B_i},\qquad
 F(B_i)-\rho B_i\ge\eta(B_i) B_i .
\]
The values of \(M(B_i)\) and \(k(B_i)\) are independent of the field.
One may require simultaneously
\(k(B_i)=B_i^{1/2-o(1)}\) and
\(F(B_i)-\rho B_i=B_i^{1-o(1)}\).
For each field \(K\), no finite list of multilinear identities in this
signature defines the same finite-dimensional \(K\)-algebras.
\end{theorem}

The order of quantifiers matters. Theorem~\ref{thm:uniform} permits
a different system at each budget. In Theorem~\ref{thm:slow} the
system is fixed once \(\rho,\eta\) are chosen. Taking
\(\eta(B)=1/\log_2(B+2)\) rules out every bound \(O(B^\alpha)\)
with \(\alpha<1/2\) for that one system. The example uses infinitely
many identities, so this conclusion does not settle the corresponding
question for finite lists. The restriction \(\rho<1\) is necessary.
At the maximal rate \(\log_2 r\), Proposition~\ref{prop:end} gives
\(k(B)=1\) for all \(B\), even for an infinite list.

\subsection{Context and proof strategy}
Guterman and Kudryavtsev~\cite{GK20,GK22,GK24} study length via
characteristic sequences, including the case of nonunital algebras.
We also record the degrees at which new directions appear. Our
optimization fixes the excess budget, maximizes length over an identity
class, and then minimizes the dimension of a generating space.
In particular, we may change the model. This distinguishes the
problem from bounding the number of generators of a given algebra,
as in First and Reichstein~\cite{FR}.

Two related compression results concern a single multiplication.
Kruse and Price~\cite[Corollary~5.3]{KP} find a subalgebra with a
bounded number of directions modulo the square of a nilpotent
algebra, preserving that square. Poonen~\cite[Corollary~10.3]{Poonen}
restricts a symmetric bilinear map while preserving the span of
its values. Here intermediate spaces can occur repeatedly in a
single expression. Their dimensions must be counted across degrees.

Our triangular degeneration is related to Borel-fixed initial spaces
\cite{Sherman}. We give a ground-field construction in finite spaces
of labelled terms. Section~\ref{sec:count} shows how the failure to
delete a generator forces dimensions in earlier degrees.
Section~\ref{sec:integral} constructs matching examples. The column
alternations used there are classical in the theory of symmetric
groups \cite{James}. We arrange the slots so that the recovery
coefficient in the second construction is one over the integers.

For a fixed system, a large cost would force exponential growth
at a smaller budget. Section~\ref{sec:fixed} derives this implication
by changing the generating subspace and testing every short word
against a functional. Section~\ref{sec:slow} combines delayed
determinant constructions at separated budgets. Mishchenko and
Valenti~\cite{MV} use infinite words to construct families with
controlled codimension growth. Our rate uses the length needed to span a model
under a dimension constraint, whereas codimensions count independent
multilinear operations at a given arity.

\section{Graded models and triangular substitutions}\label{sec:models}

\subsection{The list of degrees}
Let \(P_{\le j}\) be the span of the words of degree at most \(j\) on
\(S\), with \(P_{\le0}=0\). In the associated graded algebra
\[
 G=\bigoplus_{j\ge1}G_j,\qquad G_j=P_{\le j}/P_{\le j-1},
\]
operations add degrees. Indeed, lowering the filtration index of any
one input lowers the output bound by one. Every identity is inherited
by \(G\). On homogeneous inputs all terms have the same total degree,
so one can project the original equation to that degree and then use
multilinearity. The piece \(G_1=S\) generates \(G\). Its last occupied
degree is \(L(A,S)\). Conversely, in any positive grading generated by
\(G_1\), the words of degree \(j\) on \(G_1\) span exactly \(G_j\).

In a nonzero top word on \(G_1\) all subtree values are nonzero.
Along each path the degrees of internal vertices increase strictly
towards the root, and every such degree occupies a nonzero piece.
Thus the height, counted in internal vertices, is at most the excess.
It follows that \(1\le M(B)\le r^B\), with a nonempty set of possible
lengths because all operations may be zero. Both extrema in the
introduction are attained. Extra independent directions on which all
operations vanish can be added to both \(G\) and \(G_1\) without
changing excess or length. Hence a generating dimension \(k\) is
possible for a maximizer if and only if \(k\ge k(B)\).

\begin{lemma}[Cutting the list]\label{lem:cut}
For a graded model generated in degree one with excess \(b\),
list the occupied degrees above one with
their multiplicities in nondecreasing order as \(u_1,\ldots,u_b\),
and set \(u_0=1\). For \(0\le i\le j\le b\),
\[
             \log_2 u_j-\log_2 u_i\le F(j-i).
\]
Moreover \(F(a+c)\le F(a)+F(c)\) and
\(\sigma=\lim_{B\to\infty}F(B)/B=\inf_{b\ge1}F(b)/b\).
\end{lemma}
\begin{proof}
Order a homogeneous basis above degree one as in the list. Discard
the vectors after position \(j\) by taking a quotient. They span an
ideal since every operation strictly increases the degree of each
homogeneous input. This includes a cut inside a repeated degree.
In the quotient take \(G_1\) and the first \(i\) additional vectors
as generators. Their excess is \(j-i\). Each has degree at most
\(u_i\), so words on them of degree at most \(M(j-i)\) can span the
quotient only if \(u_j\le u_i M(j-i)\). For a maximizer at \(a+c\)
with excess \(b\le a+c\), set \(i=\min(a,b)\). Apply the bound
to \([0,i]\) and \([i,b]\). Since \(b-i\le c\), monotonicity gives
\(F(a+c)\le F(a)+F(c)\). Subadditivity
gives the limit formula by writing \(B=tb+j\), \(0\le j<b\),
and dividing \(F(B)\le tF(b)+F(j)\) by \(B\).
\end{proof}

\subsection{A dual description}
Write \(V=G_1=K^k\), let \(L\) be the last occupied degree and use
the basis \(e_1,\ldots,e_k\) with dual letters \(x_1,\ldots,x_k\).
For \(1\le j\le L\), form \(T_j\) by taking a copy of \(V^{\otimes j}\)
for each ordered operation tree of degree \(j\). The evaluation
\(T_j\to G_j\) is onto. Its dual identifies \(G_j^*\) with a space
\(E_j\subseteq T_j^*\) of dimension \(w_j=\dim G_j\).
In particular \(E_1=V^*\).

Each choice of root operation and ordered child degrees \(b_1,\ldots,b_a\)
with sum \(j\) specifies a summand \(\bigotimes_u T_{b_u}\) of \(T_j\).
Write \(\pi\) for the corresponding dual projection. Then
\begin{equation}\label{eq:compat}
               \pi E_j\subseteq E_{b_1}\otimes\cdots\otimes E_{b_a}.
\end{equation}
Conversely, these inclusions say exactly that the annihilators
\(E_j^\perp\) form an ideal of the term algebra truncated above \(L\).
Indeed inserting an annihilator in any one slot kills every output
functional. The quotient has the prescribed dimensions. To impose
the identities it suffices to require each \(E_j\) to annihilate
all degree-\(j\) substitutions of homogeneous terms into the identities.
Above \(L\) the equations hold automatically.

A coordinate word in \(T_j^*\) has \emph{weight}
\(\lambda=(\lambda_1,\ldots,\lambda_k)\) counting its letters, with the
tree shape unchanged. Call a model \emph{triangular} if each \(E_j\)
splits into weight spaces and is stable coefficient by coefficient
under every substitution
\begin{equation}\label{eq:shear}
                  x_b\longmapsto x_b+z x_a\qquad (a<b).
\end{equation}
All other letters are fixed. The indeterminate \(z\) is formal.

\begin{lemma}[Triangular model]\label{lem:tri}
Every graded model generated in degree one can be replaced over \(K\)
by a triangular one with the same graded dimensions and satisfying
the same prescribed identities.
\end{lemma}
\begin{proof}
Act simultaneously on the dual letters by an invertible linear
change over \(K(z)\). The identity tests extend to this field
by multilinearity, since substitutions of basis terms over \(K\)
suffice. A change of letters commutes with every root projection
and merely changes the inputs tested. Thus it preserves
\eqref{eq:compat} and the tests even when \(K\) is finite.

Use polynomial row bases for the transformed \(E_j\), clearing
denominators. Leave the zero spaces unchanged. For each nonzero
space choose a nonzero maximal minor of highest degree
in \(z\) and normalize its columns to the identity matrix. Each
entry is a ratio of minors regular at infinity. Evaluating there
keeps the dimension and gives a space over \(K\). Containment
\eqref{eq:compat} persists, since in these bases it is the vanishing
of the augmented minors of the tensor product of the child bases.
The linear identity tests persist separately, even for an infinite
list.

Equivalently the limiting exterior line in
\(\bigwedge^{w_j}T_j^*\) is represented by the highest coefficient
of the wedge of the rows. Use the scalar line if \(w_j=0\).
Choose integers \(c_1>\cdots>c_k>0\) separating the weights in all
these finite exterior powers by the score \(\sum c_i\lambda_i\).
Powers of a sufficiently large base suffice. First scale
\(x_i\mapsto z^{c_i}x_i\) and take limits. Every new exterior line
has a single weight. Consequently each represented space splits
by weights. Indeed, a nonzero decomposable exterior vector \(p\)
determines its space as \(\{v:v\wedge p=0\}\). Scale the letters
by independent indeterminates.
The exterior line, and hence the space, is invariant. Comparing
coefficients in the quotient by the space recovers each weight component.

If a shear \eqref{eq:shear} fails to preserve a space coefficientwise,
apply it to all spaces and take limits again. In each exterior line,
the coefficient at \(z^e\) shifts its weight by
\(e(\epsilon_a-\epsilon_b)\), where the \(\epsilon_i\) are the unit
vectors. Thus all lines remain homogeneous. No score decreases,
and one increases strictly, since a constant transformed wedge
would preserve its space over \(K(z)\). The sum of scores has
only finitely many possible values. Iteration terminates.
\end{proof}

The new multiplication table may differ from the initial one.
This freedom is essential to the argument over finite fields.
The proof never has to find a rational point in a prescribed open set.

\section{What prevents deletion of a generator?}\label{sec:count}
Work in a triangular model on \(k\ge2\) generators. Call a vector of one weight a \emph{weight vector}. A weight is
\emph{marked} if \(\lambda_k>0\). Let \(d_j\) count the distinct
marked weights present in \(E_j\), and put \(p_j=\sum_{l<j}d_l\).
Thus \(d_1=1\). For \(i<k\) let \(D_i\) be the coefficient of \(z\)
in \(x_k\mapsto x_k+zx_i\). This is the sum over single replacements.
By triangularity \(D_iE_j\subseteq E_j\). For a nonzero marked weight
vector \(f\), call \(i\) \emph{active} if \(D_i f\ne0\) and let
\(a(f)\) count the active indices.

\begin{lemma}[Cancellation at a root]\label{lem:changes}
If \(f\in E_j\) is a nonzero marked weight vector, then
\(a(f)\ge k-1-qp_j\), where \(q=r-1\).
\end{lemma}
\begin{proof}
The claim is immediate for \(x_k\). For \(j>1\) take a nonzero
projection \(\pi f\) in \eqref{eq:compat}. Split it by the ordered
tuple of weights of the factors. Among all marked factors of all
nonzero components choose one of smallest child degree \(b\).
Number this factor first for the proof, and write
\((\lambda^1,\ldots,\lambda^a)\) for the chosen tuple.
Contract the other factors against functionals supported on their
selected weights to give a nonzero \(g\in E_b\) of weight
\(\lambda^1\). The total weight determines this remaining weight.

If \(D_i g\ne0\) but \(D_i f=0\), project and contract the latter
equation in the same way. Single replacement acts as a sum over
children. The first contribution \(D_i g\) must be cancelled by
a change in another factor \(u\). Before this change its weight was
\(\lambda^u+\epsilon_k-\epsilon_i\), which is marked. Hence \(b_u\ge b\)
by the minimum taken over \emph{all} components. For fixed \(u\) these
weights are distinct as \(i\) varies. It follows that
\[
 a(g)-a(f)\le \sum_{u>1:\, b_u\ge b}d_{b_u}
          \le q\sum_{b\le l<j} d_l .
\]
The induction hypothesis for \(g\) uses only \(l<b\), proving the bound.
\end{proof}

\begin{lemma}[Counting weights]\label{lem:weights}
With \(x_+=\max(x,0)\), every \(j>1\) satisfies
\begin{equation}\label{eq:weights}
              w_j\ge\sum_{v=0}^{d_j-1}\bigl(k-q(p_j+v)\bigr)_+ .
\end{equation}
\end{lemma}
\begin{proof}
Choose a nonzero \(f_\lambda\) in each marked weight. The present
weights include
\[
 C_\lambda=\{\lambda\}\cup
 \{\lambda-\epsilon_k+\epsilon_i:D_i f_\lambda\ne0,\ i<k\}.
\]
By Lemma~\ref{lem:changes}, \(|C_\lambda|\ge k-qp_j\).
For \(\lambda\ne\nu\), an intersection point would express
\(\lambda-\nu\) as \(\epsilon_b-\epsilon_a\) for two distinct
indices, possibly including \(k\). This ordered pair is unique,
so there is at most one intersection point. Adding a set after
\(v\) others gives at least \((k-qp_j-v)_+\) new weights.
Use \(q\ge1\) and count at least one dimension per weight.
\end{proof}

\begin{proposition}[Dimension forced by the extremum]\label{prop:mass}
Let \(k=k(B)\ge2\), and grade any maximizer on \(k\) generators.
There is a set of at most \(m=\lceil(k-1)/q\rceil\) degrees above
one whose total dimension is at least \(b_r(k)\). In particular \(k(B)\le K_r(B)\).
\end{proposition}
\begin{proof}
Pass to the triangular model, retaining all dimensions. Its last
degree \(L\) exceeds one. If an unmarked weight survived in \(E_L\),
a word on \(e_1,\ldots,e_{k-1}\) would be nonzero in degree \(L\).
The subalgebra they generate would still have length \(L\).
Its degree-one part has dimension \(k-1\), and none of its higher
pieces increases in dimension. Its excess is therefore at most
\(B\), contrary to the choice of \(k\). Thus all weights at
the top are marked. Choose a top weight vector \(f\ne0\) with
least last multiplicity. Every \(D_i f\) vanishes, since its last
multiplicity would be smaller. Lemma~\ref{lem:changes} gives \(p_L\ge m\).

For \(2\le j<L\), the nonempty intervals
\([p_j,p_j+d_j-1]\) partition the integers from \(1\) to \(p_L-1\).
Select the degrees containing \(1,\ldots,m-1\) in their intervals,
and also \(L\). By \eqref{eq:weights} a degree covering several
selected integers pays their entire sum of contributions \(k-qa\).
The top contributes at least one more dimension. The resulting
total is at least \(b_r(k)\), proving the assertion.
\end{proof}

\begin{corollary}\label{cor:cost}
If \(k=k(B)\ge2\), there are nonnegative integers \(t_0,\ldots,t_m\)
such that
\begin{equation}\label{eq:cost}
           \sum_{\nu=0}^m t_\nu\le B-b_r(k)+m,\qquad
           F(B)\le\sum_{\nu=0}^m F(t_\nu).
\end{equation}
If \(\LL(N)\) is the largest length at total dimension at most \(N\)
in the same system, then \(M(B)\le\LL(B+K_r(B))\).
\end{corollary}
\begin{proof}
In the list of Lemma~\ref{lem:cut}, each selected degree with
multiplicity \(w\) contributes \(w-1\) consecutive zero increments
of \(\log_2 u_j\). Omit those intervals. The remaining at most \(m+1\)
segments have the stated total size and still account for the
full logarithmic length. Apply the cut bound to each segment and pad
by zeros. The last assertion uses a maximizer with \(k(B)\) generators.
\end{proof}

For example, \(F(t)\le t\log_2 r\) gives a finite-budget constraint
on the distance from the largest possible length. With \(k=k(B)\ge2\),
\begin{equation}\label{eq:deficit}
 B-\log_r M(B)\ge b_r(k)-m
   =\sum_{a=1}^{m-1}(k-1-qa).
\end{equation}
For binary operations this lower bound is \(\binom{k-1}{2}\).
Thus a binary system requiring four generators at budget \(B\) has
\(M(B)\le 2^{B-3}\).

\begin{proposition}\label{prop:positive}
For a fixed system of positive rate, \(k(B)=o(\sqrt B)\).
If \(F(B)=\sigma B+O(1)\) with \(\sigma>0\), then \(k(B)=O(1)\).
\end{proposition}
\begin{proof}
It suffices to consider \(k\ge2\). From \eqref{eq:threshold},
\(b_r(k)=k^2/(2q)+O_r(k)\), so \(k=O_r(\sqrt B)\).
Write \(E(t)=F(t)-\sigma t\). For any \(\eps>0\),
\(0\le E(t)\le\eps t+C_\eps\). By \eqref{eq:cost},
\[
 \sigma(b_r(k)-m)\le \sum_\nu E(t_\nu)
                  \le\eps B+C_\eps(m+1).
\]
Here the left inequality uses \(F(B)\ge\sigma B\), and the right
uses \(b_r(k)\ge m\). Divide by \(B\), take the upper limit, and let \(\eps\downarrow0\).
For bounded \(E\), the sum is \(O(m+1)=O_r(k)\), which bounds \(k\).
\end{proof}

\section{Sharp lower bounds over the ground field}\label{sec:integral}

\subsection{Recovering a tensor from one alternation}
We work first over the integers. For ordered slots \(I\) write
\(\Alt_I\) for the signed sum of their permutations, with no
normalizing factor. Say that a scalar multilinear form \(g\) on
\(n\) vectors of dimension \(d\) satisfies a \emph{recovery identity}
if for some ordered \(d\)-tuple of distinct slots \(I\),
\begin{equation}\label{eq:recover}
                 m_0 g=P\Alt_I g ,
\end{equation}
where \(m_0\) is a positive integer and \(P\) is an integral linear
combination of permutations of the \(n\) slots. In a field where
\(m_0\) is a unit, imposing this equation on a word forces it to
vanish whenever its inputs belong to a common space of dimension
less than \(d\). This also holds in characteristic two, since equal
arguments in an alternation give pairwise cancellation.

Write \(\Delta_j\) for the determinant of the first \(j\) rows of
\(j\) input columns, and \(\Delta_0=1\). Fix \(c,d\ge1\).
On a block \(X\) of \(c+1\)
vectors in dimension \(c+d\), let \(\mathcal D_c(X)\) have \(d\) entries.
Entry \(t\) is the determinant on rows \(1,\ldots,c,c+t\).
In particular \(\mathcal D_c(e_1,\ldots,e_c,e_{c+t})=e_t\).
With the first \(c\) inputs fixed this is projection onto the last
\(d\) coordinates, so each input of a smaller form can be supplied
independently.

\begin{lemma}[Two determinant constructions]\label{lem:recover}
Suppose \(g\) satisfies \eqref{eq:recover}. Replace each argument by
\(\mathcal D_c(X_i)\), using pairwise disjoint blocks, and denote the result
by \(f\). The following forms have recovery identities with \(c+d\)
alternating slots and the coefficients in the table below.
\[
\begin{array}{c|c}
 \text{form}&\text{coefficient}\\ \hline
 f=g(\mathcal D_c(X_1),\ldots,\mathcal D_c(X_n))&(c+1)!\,m_0\\[2pt]
 f^+=\bigl(\prod_{j=1}^{c}\Delta_j(Z_j)\bigr) f&m_0
\end{array}
\]
The auxiliary blocks \(Z_j\) have \(j\) new slots each.
\end{lemma}
\begin{proof}
Relabel so that \(I=(1,\ldots,d)\). In these slots the alternating
form is a determinant times a form \(g_0\) in the remaining slots. In symbols,
\[
 \Alt_I g=\Delta_d(I)\,g_0,\qquad
 g_0=(\Alt_I g)(e_1,\ldots,e_d,\,\cdot\,).
\]
Write \(G_0=g_0(\mathcal D_c(X_{d+1}),\ldots,\mathcal D_c(X_n))\) and
\(H=\Delta_d(\mathcal D_c(X_1),\ldots,\mathcal D_c(X_d))G_0\). By lifting each
permutation in \(P\) to whole blocks, \(m_0 f\) is an integral
sum of permutations of \(H\). The same holds after multiplying
both forms by \(Z=\prod_{j=1}^c\Delta_j(Z_j)\).

For any block, a prime denotes deletion of the last slot. For \(X=(v_1,\ldots,v_{c+1})\) put
\[
 u(X)=\sum_{b=1}^{c+1}(-1)^{c+1+b}
                 \Delta_c(X\setminus v_b)\,v_b=(0^c,\mathcal D_c(X)).
\]
The first \(c\) entries vanish by repeated rows. Expanding on the
first \(c+1\) columns gives
\begin{equation}\label{eq:expand}
 \Delta_d(\mathcal D_c(X_1),\ldots,\mathcal D_c(X_d))
 =\Delta_{c+d}\bigl(X_1,u(X_2),\ldots,u(X_d)\bigr),
\end{equation}
where \(X_1\) supplies all its columns. In this expansion the rows
\(1,\ldots,c,c+t\) on these columns have sign \((-1)^{t-1}\),
as in the first-column expansion on the left. Expanding the \(u\)'s expresses
\(H\) as a signed sum of products of one determinant of size \(c+d\),
\(d-1\) determinants of size \(c\), and the unchanged \(G_0\).

\smallskip
\noindent\emph{The factorial coefficient.}
First take \(J\) to be the slots of \(X_1\) followed by the last
slots of \(X_2,\ldots,X_d\). Then
\[
 \Alt_J f=(c+1)!\,\Delta_{c+d}(J)
                     \prod_{i=2}^d\Delta_c(X'_i)\,G_0 .
\]
To check the coefficient, put the ordered coordinate basis in \(J\).
A surviving permutation puts all \(c\) low basis vectors and one
high vector in \(X_1\). All \((c+1)!\) orders contribute equally
because the two signs agree. Permuting the high vectors yields
exactly the alternating sum defining \(g_0\). This calculation
determines the full tensor by alternation. Thus \((c+1)!\,H\)
is an integral sum of permutations of \(\Alt_J f\).

\smallskip
\noindent\emph{Keeping the original coefficient.}
For \(f^+\), let \(J^+\) consist of the last slots of
\(Z_1,\ldots,Z_c,X_1,\ldots,X_d\), in that order. Now
\begin{equation}\label{eq:unit}
 \Alt_{J^+}f^+=\Delta_{c+d}(J^+)
   \prod_{j=1}^c\Delta_{j-1}(Z'_j)
   \prod_{i=1}^d\Delta_c(X'_i)\,G_0 .
\end{equation}
Again evaluate the selected slots on the ordered coordinate basis.
The last slot of \(Z_j\) must receive \(e_j\), since only
\(e_1,\ldots,e_j\) can contribute and the earlier slots in \(J^+\)
have used the first \(j-1\) vectors. The remaining permutations of
the high vectors supply \(G_0\), with no factorial. Every product
in the expansion of \(ZH\) now matches the right side of
\eqref{eq:unit} up to a slot permutation and sign. The extra
size-\(c\) determinant comes from \(Z_c\). More explicitly, pair
\(Z_1,\ldots,Z_{c-1}\) with the truncated blocks
\(Z'_2,\ldots,Z'_c\) by size. The \(d-1\) minors from the \(u\)'s
together with \(Z_c\) match \(X'_1,\ldots,X'_d\). This pairs all
slots outside the large determinant and the unchanged \(G_0\). Composing with
the lifted \(P\) proves the two identities.
\end{proof}

\begin{example}\label{ex:tiny}
For \(c=d=1\), with \(a\) the first coordinate and
\([x,y]=\det(x,y)\), the form \(f^+(z,x,y)=a(z)[x,y]\) satisfies
\[
 \Alt_{z,y} f^+=a(x)[z,y],\qquad
 (1-(x\,y))\Alt_{z,y} f^+=f^+ .
\]
Here \((x\,y)\) exchanges the indicated slots. The extra input \(z\)
avoids the factor two in \(\Alt_{x,y}[x,y]=2[x,y]\).
\end{example}

\subsection{From integral forms to identities}
We describe how to enforce a generator lower bound. Suppose a finite
positively graded table generated in degree one has top degree \(L>1\)
with a one-dimensional top piece. Assume a unique ordered labelled
tree \(Q\) of degree \(L\) can give a nonzero value on degree-one
inputs. Its scalar value in a chosen top basis is a form satisfying
\eqref{eq:recover} with \(d\) alternating slots. Use the following
finite list of identities, always giving the leaves distinct variables.
\begin{enumerate}[label=(\roman*)]
\item Kill every other shape of degree \(L\) and every shape of
degree \(L+1,\ldots,rL\).
\item Impose \(m_0 Q=P\Alt_I Q\), permuting the variables.
\end{enumerate}
The table satisfies the identities on arbitrary inputs. In degree
\(L\) any input of higher degree already forces zero. A minimal
subtree of degree greater than \(L\) has degree at most \(rL\), so
all longer words vanish in every model. If the length of a generating space is \(L\), some degree-\(L\)
word on it has a value outside the span of all shorter words.
Its shape must be \(Q\). When \(m_0\) is invertible, \eqref{eq:recover}
therefore forces the generating dimension to be at least \(d\).

\paragraph{The exact bound in large characteristic.}
Start with \(k=K_r(B)\) coordinates in degree one. From a space
of dimension \(a>1\) take \(c=\min(q,a-1)\) and apply \(\mathcal D_c\) to
\(c+1\) inputs from that space, with output in a new space of
dimension \(a-c\) in \(c+1\) times the old degree. Continue to
dimension one. Use one operation per arity, with all unlisted products
zero. Every space is generated, by the basis computation preceding
Lemma~\ref{lem:recover}, and each has a unique generating shape.
The excess is \(b_r(k)\le B\). Reading the table backwards from
the last coordinate amounts to iterated application of the first
construction of Lemma~\ref{lem:recover}, starting with the identity
on a line. The resulting coefficient is a product of factorials
of integers at most \(r\). The preceding finite list therefore
forces \(k\) generators in characteristic zero and characteristic
greater than \(r\).

For example, \(K_4(8)=8\), since \(b_4(8)=8\) and \(b_4(9)=10\).
The data dimensions \(8,5,2,1\) occur at degrees \(1,4,16,32\).
The recovery coefficient is \(4!\,4!\,2!\). In the stated
characteristics the resulting system has \(M(8)=32\) and \(k(8)=8\).

\paragraph{A construction valid over every field.}
Let \(h\ge1\), \(k_h=1+qh\). Take data spaces
\(V_i=K^{k_h-qi}\) in degree \(r^i\) for \(0\le i\le h\).
For \(0\le i<h\) the \(r\)-ary operation applies \(\mathcal D_q\) to
\(r\) inputs in \(V_i\), with output in \(V_{i+1}\).
Write \(\tau_i\) for the complete \(r\)-ary tree of height \(i\).
For each \(i<h\) and \(2\le j\le q\), use the \(j\)-ary operation
on \(V_i\) to produce \(\Delta_j\) on a fresh line of degree \(jr^i\).
Form the following list, using disjoint leaves throughout.
\[
 \underbrace{\tau_i,\ \Delta_2(\tau_i,\tau_i),\ldots,
              \Delta_q(\tau_i,\ldots,\tau_i)}_{\text{one group for each }i=0,\ldots,h-1}
 \quad\text{in increasing order of }i,\quad \tau_h .
\]
For \(q=1\) each group consists only of \(\tau_i\).
Multiply the list from the left. Read the first coordinate of a data
vector or the coefficient on a line, multiply the two scalars and
put the result on a new line at each step. Give the line the sum of
the input degrees. This rule uses the same binary operation as the
other rules. Its first ordered pair is \(V_0,V_1\) when \(q=1\)
and \(V_0\) followed by the first size-two determinant line otherwise.
All later pairs start with a partial product line, so no input
types conflict. Products not specified are zero.

Even if degrees coincide, the spaces are distinct summands. Each
has a unique producing rule and hence a unique generating shape.
The last line is strictly above every other space. Its form is
obtained by the second construction of Lemma~\ref{lem:recover}
at every step. Indeed, the first group supplies the auxiliary
determinants, including the first coordinate for \(j=1\), and
the rest is the height-\((h-1)\) expression with each input
replaced by \(\mathcal D_q\). This also proves nonvanishing over every
field, by lifting coordinate inputs independently at each step.
The top degree follows \(n_0=1\),
\(n_h=rn_{h-1}+q(q+1)/2\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:uniform}]
The three contributions to the excess are the data spaces above
degree one, the auxiliary determinant lines and the partial products.
Their sum is
\[
 B_h=b_r(1+qh)+(q-1)h+qh=\frac{q h(h+3)}2.
\]
The finite list above, with recovery coefficient one, forces
\(k_h\) generators at length \(n_h\).
For \(B_h\le B<B_{h+1}\) this proves the lower bound, with \(h=0\)
using the trivial one-generator bound. The upper bound is
Proposition~\ref{prop:mass}. Since \(b_r(k)=k^2/(2q)+O_r(k)\),
both bounds have the stated leading term. The exact case was
proved by the first construction.
\end{proof}

\begin{example}[The first binary budget in characteristic two]\label{ex:swap}
Here \(s_{2,K}(1)=1\), although \(K_2(1)=2\). To see this,
fix any system with binary products \(\mu_1,\ldots,\mu_a\).
If \(M(1)=1\), a line with zero products suffices. Otherwise some
product is nonzero. Let \(U\subseteq K^a\oplus K^a\) be the solution
space of the degree-two identities, interpreting its two blocks as
the scalar values of \(\mu_j(x,y)\) and \(\mu_j(y,x)\). Include
also the equations with \(x,y\) interchanged. A linear functional
detecting a nonzero product shows \(U\ne0\).
The block swap \(\theta\) preserves \(U\), and
\((\theta-1)^2=0\) in characteristic two. Thus \(U\) contains
a nonzero fixed vector \((c,c)\).

On a basis \(v,z\) set \(\mu_j(v,v)=c_j z\) and all products
involving \(z\) equal to zero. The degree-two identities hold
by the choice of \(c\), and all longer words vanish. The line
\(Kv\) generates this algebra with excess one and length two.
\end{example}

\section{Why one fixed system costs less}\label{sec:fixed}

By Proposition~\ref{prop:positive} it remains to exclude a
square-root cost at rate zero. We prove the following implication
by changing the generating subspace of a quotient. A functional
will certify that every expression it detects has many leaves.

\begin{proposition}[Extraction at a smaller budget]\label{prop:extract}
For each \(C\ge1\) and \(r\ge2\) there exist \(a,c>0\) and \(k_0\)
with the following property. Suppose a triangular model of \(\R\)
has \(k\ge k_0\) generators in degree one, total dimension \(N\le Ck^2\)
and a nonzero marked weight vector in its dual killed by at least
\((k-1)/2\) of the operators \(D_i\). Then the same system satisfies
\[
                            F(\lceil ak\rceil)\ge ck .
\]
\end{proposition}

We first bound how many individual replacements can act on one
word. This will bound the dimension of a space of functionals.
Finally, we enlarge the generating space while retaining a functional
that annihilates every short word.

Let \(J\) be the first degree with such a vector, and fix one,
\(f\in E_J\). We have \(J>1\). Call the degrees below \(J\)
\emph{earlier}. Each nonzero marked weight vector there has at
least \(k/2\) active indices, since the number active is an integer
strictly greater than \((k-1)/2\). The algebra splits by weights
dual to those of the \(E_b\). Each weight space is spanned by
individual words evaluated on the original generator basis. We
call these \emph{basis words}, without assuming independence.

\subsection{A bounded number of simultaneous changes}
On a homogeneous piece let \(R_i\) be the transpose of \(D_i\).
It sends \(e_i\) to \(e_k\), kills the other generators, and acts
as a derivation for each operation. Indeed on basis words it sums
over single replacements of leaves, and this descends to the
quotient by \(D_i E_b\subseteq E_b\). A nonzero image shifts the
weight by \(\epsilon_k-\epsilon_i\).

For \(b<J\), form a graph on its \(d_b\) marked weights. Join two
if their difference is \(\epsilon_i-\epsilon_j\) for distinct
\(i,j<k\). Let \(A_b\) be the indices used by these edges.
A spanning forest already uses all of them, since each difference
is a sum of differences on a forest path. Thus
\(|A_b|\le\min(k-1,2d_b)\). To estimate this minimum, take
\(d'=\min(d_b,\lfloor k/2\rfloor)\) distinct marked weights and
one nonzero vector per weight. Each gives at least \(k/2\) shifted
weights, and two such sets share at most one, as in
Lemma~\ref{lem:weights}. Consequently
\[
 w_b\ge kd'/2-\binom{d'}2\ge kd'/4,\qquad
 |A_b|\le 2d'\le 8w_b/k .
\]
The second estimate uses \(k-1\le2\lfloor k/2\rfloor\)
when the cap is active. Summation gives \(\sum_{b<J}|A_b|\le8N/k\).

Discard every index occurring in more than \(D=\lceil128C\rceil\)
sets \(A_b\). At most \(k/16\) indices are lost. Write the remaining
indices in increasing order as \(i_1,\ldots,i_n\). For \(k\) large,
\(n\ge7k/8\). Put
\[
      \partial_t=D_{i_t},\qquad P_t=R_{i_t},\qquad
      L_*=r^D,\qquad H=rL_* .
\]
Here \(L_*,H\) are constants as \(k\) grows.

\begin{lemma}\label{lem:tree}
For a single earlier basis word \(u\), at most \(L_*\) of the
\(P_tu\) are nonzero.
\end{lemma}
\begin{proof}
For each surviving index follow it at the root to one child where
it survives, using the derivation rule. Continue down the word,
choosing one child per index at each visited vertex. At a branching
vertex of the resulting subtree, two or more indices survive on
the same word of some degree \(b\). Their images have marked weights
whose differences are edges of the graph. Thus every passing
index belongs to \(A_b\). Along a path the degrees decrease strictly,
so an index encounters at most \(D\) branching vertices. Each
root-to-leaf path in the selected subtree carries an index to its
end. Contracting vertices with a single continuation leaves at
most \(r^D\) leaves. At a generator leaf only one index can survive.
\end{proof}

\subsection{From numbers of weights to their dimensions}
For an earlier nonzero marked weight vector \(g\), let \(s(g)\)
be the number of initial consecutive positions \(t\) for which
\(\partial_tg=0\). There is an active position after the deletions.
Let \(W\) be the direct sum of the earlier marked spaces in the dual.

\begin{lemma}\label{lem:rank}
After any active position of \(g\) at most \(L_*-1\) positions are
inactive. Moreover, for \(k\) sufficiently large,
\(\dim W\le8L_*^2 N/k\).
\end{lemma}
\begin{proof}
Suppose \(\partial_tg\ne0\). If \(v>t\) is inactive, let \(Y\)
replace one \(x_{i_v}\) by \(x_{i_t}\), summed over positions.
This operator preserves \(E_b\) by triangularity. On tensors
\([Y,\partial_v]=\partial_t\), since changes at distinct leaves
commute. Hence \(\partial_v Yg=-\partial_tg\). Take a single
basis word \(u\) on which \(\partial_tg\) does not vanish. Then
\(P_tu\ne0\), and \(P_vu\ne0\) for every such \(v\), with the
same \(u\). Apply Lemma~\ref{lem:tree}.

The first active position precedes the last \(\lfloor k/4\rfloor\)
positions for every such \(g\), since \(s(g)<(k-1)/2\).
Any group of \(L_*\) positions in that tail is therefore jointly
injective on \(W\). Indeed, a fixed \(\partial_t\) sends distinct
weights to distinct weights whenever nonzero, so its kernel splits
by weight and degree. There are at least \(k/(8L_*)\) disjoint
groups for large \(k\). Put \(U=\bigoplus_{b<J} E_b\). Then
\[
 \frac{k}{8L_*}\dim W
 \ \le\ \sum_t\rank(\partial_t|_W)
 \ \le\ \sum_t\rank(\partial_t|_U)
 \ =\ \sum_t\rank(P_t|_{U^*})
 \ \le\ L_*N.
\]
For the last inequality, choose a basis of individual words in
\(U^*\). Each contributes to at most \(L_*\) nonzero columns
across the matrices, by Lemma~\ref{lem:tree}. The transposes are
taken on all earlier spaces, since a shift can remove the mark.
\end{proof}

\subsection{How a vanishing condition passes to a child}
A contraction of \(g\) at a child of a root operation is the
functional obtained by fixing all other inputs at vectors homogeneous
in degree and weight. We use matching degrees with sum equal to
the degree of \(g\). A nonzero contraction has one weight.

\begin{lemma}\label{lem:inherit}
Let \(g\) be a nonzero marked weight vector of degree at most \(J\).
Any nonzero marked contraction \(h\) satisfies
\[
             s(h)\ge\#\{t:\partial_tg=0\}-H .
\]
In particular \(s(h)\ge s(g)-H\) if \(g\) is earlier.
\end{lemma}
\begin{proof}
First let the fixed inputs be basis words. If \(\partial_tg=0\)
but \(\partial_t h\ne0\), the derivation rule requires a nonzero
\(P_t\) on a fixed input. This accounts for at most \((r-1)L_*\)
positions. At most \(L_*-1\) additional zeros of \(h\) follow its
first active position, by Lemma~\ref{lem:rank}. Now expand arbitrary
fixed inputs into basis words of their specified weights. All nonzero
contractions in the expansion have the same marked weight. They are
killed on the same prescribed initial segment, so their sum is too.
\end{proof}

Take a nonzero evaluation of \(f\) on a basis word. A child at the
root must carry a marked weight. Its contraction \(g_0\) is earlier
and satisfies
\begin{equation}\label{eq:start}
                 s(g_0)\ge(k-1)/2-k/16-H\ge k/4
\end{equation}
for large \(k\). We now use only the quotient \(A\) obtained by
discarding degrees at least \(J\), so \(W\subseteq A^*\).

\subsection{A generating space of small codimension}
Put \(W_j=W\cap\bigcap_{t\le j}\ker\partial_t\), with \(W_0=W\).
Define
\[
            Z=\sum_{t=1}^n\partial_t W_{(t-4H)_+},\qquad
            S=A_1+Z^\perp\subseteq A .
\]
Each summand of \(Z\) has dimension at most
\(\dim W_{(t-4H)_+}-\dim W_t\). Summing counts each successive
drop at most \(4H\) times, so
\begin{equation}\label{eq:small}
 \dim A-\dim S\le\dim Z\le4H\dim W\le32H L_*^2 N/k .
\end{equation}
The space \(S\) generates \(A\) because it contains \(A_1\).
It splits by the original degrees and weights. Choose a basis
respecting these decompositions. A leaf in this new basis counts
as one input regardless of its original degree.

\begin{proof}[Proof of Proposition~\ref{prop:extract}]
Set \(\alpha=2^{1/(2H)}\). We claim that every word on the new
basis detected by \(\partial_tg\), for an earlier nonzero marked
weight vector \(g\), has at least
\[
                V(s(g),t)=\alpha^{s(g)}-\alpha^{t-4H}
\]
leaves. Detection means that the functional is nonzero on the word's
value. For a leaf of original degree one, detection implies \(s(g)=0\).
A leaf of higher degree lies in \(Z^\perp\), so detection requires
\(t>s(g)+4H\), in which case the bound is negative.

For a product write \(s=s(g)\). The derivation rule supplies a
child \(a\) with a contraction \(h\) such that \(\partial_t h\)
detects that child. In particular \(h\) is marked. If \(s(h)\ge s\)
the inductive bound at that child suffices. Otherwise
\(v=s(h)+1\le s\) and \(\partial_v h\ne0\). Temporarily replace
the input at \(a\) by a word in the original generator basis
detected by \(\partial_v h\). Such a word exists in the same degree,
possibly with a different weight. Since \(\partial_vg=0\), the sum
of the contributions at the other children must cancel the nonzero
term at \(a\). Choose one of them, \(b\), with nonzero contribution. The contraction \(h'\) at
\(b\) in the modified tuple therefore has \(\partial_v h'\) nonzero
on the \emph{original} input at \(b\). This is a marked contraction.
Lemma~\ref{lem:inherit} gives \(s(h),s(h')\ge s-H\). Both inductive
bounds concern distinct child subtrees of the original word, and
their sum is at least
\[
  2\alpha^{s-H}-\alpha^{t-4H}-\alpha^{s-4H}
  \ \ge\ V(s,t),
\]
since \(2\alpha^{-H}-\alpha^{-4H}=\sqrt2-1/4>1\).
This proves the claim.

Take \(t=s(g_0)+1\) in \eqref{eq:start}. The nonzero functional
\(\partial_tg_0\) kills the span of all words shorter than
\((1-\alpha^{1-4H})\alpha^{s(g_0)}\). Thus the new length is at
least this number. Its logarithm is at least \(k/(16H)\) for
large \(k\), while \eqref{eq:small} bounds the excess by
\(32H L_*^2 C k\). We may take \(a=32H L_*^2 C\) and \(c=1/(16H)\).
All lower cutoffs for \(k\) depend only on \(C,r\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
If the conclusion fails, along some sequence \(B\to\infty\) the
minimum \(k=k(B)\) is at least \(\delta\sqrt B\) for a fixed
\(\delta>0\). Grade a minimizer and take its triangular model.
Its dimension is at most \(B+k\le(1+\delta^{-2})k^2\). The proof
of Proposition~\ref{prop:mass} supplies a marked top weight vector
killed by all \(D_i\). Proposition~\ref{prop:extract} yields
\(F(\lceil ak\rceil)\ge ck\) with uniform positive constants along
the sequence. Since this is the same function \(F\) throughout,
Lemma~\ref{lem:cut} gives \(\sigma\ge c/a>0\).
Proposition~\ref{prop:positive} contradicts the chosen sequence.
\end{proof}

\section{One fixed binary system with large costs}\label{sec:slow}

We now prove Theorem~\ref{thm:slow}. A finite construction forces a
large generating dimension at one budget. To combine infinitely many
such constructions, we slow the branching in each later table enough
that it satisfies all earlier equations, even on inputs taken from
the middle of the table.

\subsection{Two ways to advance one step}
Use a single binary product with rules on ordered pairs of spaces,
all unlisted pairs giving zero. At an \emph{ordinary} step we apply
a specified bilinear map. A \emph{delay} sends a vector to a fresh
copy of its space multiplied by the first coordinate of a degree-one
input on the right. In a nonzero evaluation with inputs in single
spaces, the right child of a delay must be a leaf, since products
have degree at least two. Any nonzero evaluation admits such a
nonzero choice of input components by multilinearity.

If a nonzero word has height at most \(H\) and every path uses at
most \(a\) ordinary vertices, its leaf count is at most
\begin{equation}\label{eq:leaves}
                            (H+1)2^a.
\end{equation}
Induct on height. A delay adds one leaf, while an ordinary vertex
allows two children with at most \(a-1\) ordinary vertices per path.

To spread \(\ell\) ordinary steps over \(A\ge\ell\ge1\) steps, put
\[
        d_j=\lceil jA/\ell\rceil-\lceil(j-1)A/\ell\rceil,
                    \qquad 1\le j\le\ell .
\]
Perform ordinary step \(j\) followed by \(d_j-1\) delays. A segment
of \(H'\) internal vertices in this schedule contains at most
\(2+(\ell/A)H'\) ordinary vertices. The distance between the first
and last of \(a\ge1\) consecutive ordinary vertices is at least
\((a-1)A/\ell-1\). This proves the bound also for segments beginning
or ending partway through a group of delays.

\subsection{A finite table and its final tree}
For \(d\ge2\) take the second construction of Section~\ref{sec:integral}
with \(r=2\), \(h=d-1\). Its data spaces \(V_i\) have dimensions
\(d-i\) for \(0\le i\le d-1\), at degrees \(2^i\).
The left-associated product of \(\tau_0,\ldots,\tau_{d-1}\) produces
partial product lines at degrees \(2^j-1\), \(2\le j\le d\).
Thus all occupied degrees are distinct across these spaces.
Its excess and top degree are
\[
                  b_d^*=\binom d2+d-1,\qquad N_d=n_{d-1}=2^d-1 .
\]

Fix an integer \(D\ge1\). Replace each output space above degree
one by \(D\) successive copies. Use the original operation to reach
the first copy from completed inputs, then \(D-1\) delays to reach
the completed copy. A space of old degree \(n>1\) now occupies
degrees \(1+D(n-2)+s\), \(1\le s\le D\). This follows by adding
the two completed child degrees and then one per delay. The intervals
for different spaces are disjoint.

Append \(\ell\) ordinary squarings to the last completed line, each
time squaring the previous completed line into a new line, spread
over \(A\) steps as above. No delay conflicts with an ordinary
operation because the left input of a delay is an intermediate
copy. Each space is generated by a unique ordered shape. Indeed
its producing rule is unique and spans it on the specified inputs.
The new excess \(B_*\) and top degree \(L\) are
\begin{equation}\label{eq:table}
 B_*=D b_d^*+A,\qquad L_0=1+D(N_d-1),\qquad
 L_j=2L_{j-1}+d_j-1,\qquad L=L_\ell .
\end{equation}

\Needspace{17\baselineskip}
\begin{example}\label{ex:table}
For \(d=3,D=2,A=5,\ell=2\) the durations are \(3,2\).
The following table records every occupied degree. An entry in the
last column sums the dimensions of the copies above degree one.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Space & Degrees & Dimension per degree & Excess used\\
\midrule
Generators & \(1\) & 3 & 0\\
First determinant & \(2,3\) & 2 & 4\\
First partial product & \(4,5\) & 1 & 2\\
Second determinant & \(6,7\) & 1 & 2\\
Completed initial product & \(12,13\) & 1 & 2\\
First squaring and delays & \(26,27,28\) & 1 & 3\\
Second squaring and delay & \(56,57\) & 1 & 2\\
\bottomrule
\end{tabular}
\end{center}
The model has length \(57\), total dimension \(18\) and excess \(15\).
\end{example}

Let \(Q\) be the final tree. In one copy of the initial construction
inside \(Q\), select the original \(N_d\) input slots, leaving every
delay input fixed. Apply the recovery identity of
Lemma~\ref{lem:recover} for the original binary form to those slots. It gives
\begin{equation}\label{eq:one}
                         Q=P\Alt_I Q,\qquad |I|=d .
\end{equation}
On degree-one inputs the delays in the chosen copy supply a common
product of scalars, independent of the permutation. The rest of the
tree is linear in that copy with the other inputs fixed. Thus
\eqref{eq:one} holds. Substituting any homogeneous input of higher
degree forces both sides to vanish. Consequently in any model
satisfying this equation, \(Q\) vanishes on every generating space
of dimension below \(d\).

\subsection{Keeping earlier equations valid}
If a path in a nonzero evaluation has \(H_0\) internal vertices in
the initial part and \(H_1\) in the appended part, the number of
ordinary vertices on the path is at most
\begin{equation}\label{eq:path}
                 3+H_0/D+(\ell/A)H_1 .
\end{equation}
In the initial part, consecutive ordinary vertices are separated by
at least \(D\) edges. The appended part has the schedule bound.
The two parts occur in order along any path on which both occur.
In particular the estimate holds for arbitrary substitutions,
since the input spaces can be fixed before tracing the path.

Consider tables indexed by \(i\), with strictly increasing budgets
\(B_i\) and top degrees \(L_i^*\), final shapes \(Q_i\) and generator
counts \(d(i)\). Assume that in every later table all nonzero
evaluations of height at most \(B_i\) have fewer than \(L_i^*\)
leaves. For each \(i\) take the equation \eqref{eq:one} for \(Q_i\).
Also forbid all shapes of height at most \(B_i\) having more than
\(L_i^*\) leaves, and all in that height range with \(L_i^*\)
leaves except \(Q_i\). These form a finite group of equations at
each \(i\), using independent variables at the leaves.

Every table satisfies the entire list. For group \(i\), earlier
tables have smaller top degree, the designated table has its unique
top tree, and later tables satisfy the strict leaf bound. This last
argument applies to the permuted terms because their shape is
unchanged and \(Q_i\) has height at most \(B_i\). Conversely, grade
a competing model of excess at most \(B_i\). A nonzero top word
has height at most \(B_i\). The forbidden shapes cap its degree at
\(L_i^*\), and equality requires \(Q_i\), hence at least \(d(i)\)
generators by \eqref{eq:one}. The designated table attains both
bounds. We have proved
\begin{equation}\label{eq:exact}
                  M(B_i)=L_i^*,\qquad k(B_i)=d(i).
\end{equation}

\Needspace{15\baselineskip}
\subsection{Choosing the budgets}
\begin{proof}[Proof of Theorem~\ref{thm:slow}]
Replace \(\eta(B)\) by \(\max\{\eta(B),1/\log_2(B+2)\}\).
Choose \(1>s_1>s_2>\cdots>\rho\) with \(s_i\to\rho\).
At step \(i\) set \(D=\lceil1/s_i\rceil\) and choose an integer
\(C_i\ge1\) with \(s_i C_i/(1+C_i)>s_{i+1}\).
For a large integer \(d=d(i)\) use
\[
   A=C_i D b_d^*,\qquad \ell=\lfloor s_i A\rfloor,\qquad
   B_i=(1+C_i)D b_d^* .
\]
At fixed \(i\), as \(d\to\infty\), the ratio \(d/\sqrt{B_i}\)
tends to \(\sqrt{2/((1+C_i)D)}>0\), and \(\ell/B_i\) tends to
\(s_i C_i/(1+C_i)>s_{i+1}\). Hence \(d\) can be chosen to make
the budgets and top degrees strictly increasing and to ensure
\begin{align}
 d&\ge\eta(B_i)\sqrt{B_i},\qquad \eta(B_i)\le s_{i+1}-\rho,\nonumber\\
 \log_2 L_i^*&\ge\ell>s_{i+1}B_i+4+\log_2(B_i+1).
 \label{eq:margin}
\end{align}
The first inequality on the second line follows from the squarings.

Writing the table index as a subscript, for every \(j>i\) we have
\(\max\{1/D_j,\ell_j/A_j\}\le s_j\le s_{i+1}\). By \eqref{eq:path} and \eqref{eq:leaves}, a nonzero
word of height at most \(B_i\) there has log leaf count at most
\(3+s_{i+1}B_i+\log_2(B_i+1)\), strictly below \(\log_2 L_i^*\).
Thus \eqref{eq:exact} applies. In the designated table itself the
same estimates with \(s_i\) give
\[
 s_{i+1}<\frac{F(B_i)}{B_i}\le
                  s_i+\frac{3+\log_2(B_i+1)}{B_i}.
\]
The full limit exists by Lemma~\ref{lem:cut}, so it equals \(\rho\).
The estimates in \eqref{eq:margin} give both claimed lower bounds.
Since \(\eta(B_i)\ge1/\log_2(B_i+2)\), the additional exponents
follow from Theorem~\ref{thm:fixed} and \(F(B)-\rho B=o(B)\).

\smallskip
\noindent\emph{Why no finite list suffices.}
Fix a field. The first \(i\) groups alone have rate at least
\(s_{i+1}\). To see this, start with one generator and square a line
\(\ell=\lfloor s_{i+1}A\rfloor\) times over \(A\) steps using the
schedule above, with no initial determinant part. For all large
\(A\) this table has excess \(A\) and length at least \(2^\ell\).
For each \(j\le i\), the log leaf count of a nonzero word of height
at most \(B_j\) is bounded by \(2+s_{i+1}B_j+\log_2(B_j+1)\).
As \(s_{i+1}\le s_{j+1}\), \eqref{eq:margin} makes this strictly
smaller than \(\log_2 L_j^*\). Hence the table satisfies those groups.
Taking \(A\to\infty\) proves the asserted lower bound on the rate.

Suppose a finite list of multilinear identities of degrees at most
\(n\) defines the same finite-dimensional models as the entire
system. Choose \(i\) with \(L_{i+1}^*>n\). For any finite-dimensional
model \(E\) of the first \(i\) groups, put \(J_n=(z)\subset K[z]/(z^{n+1})\).
The algebra \(E\otimes J_n\) satisfies those groups because the
commutative associative factor is common to all terms on pure inputs.
All later identities vanish by degree. Testing a proposed identity
of degree \(a\le n\) on inputs \(x_j\otimes z\) gives its value
in \(E\) tensored with \(z^a\ne0\). Hence \(E\) already satisfies
the proposed list. This would make the first \(i\) groups have
the same rate \(\rho\) as the whole system, a contradiction.
\end{proof}

\subsection{The endpoint in every arity}
For a unital algebra with one binary product and maximal length at
fixed dimension \(n>2\), the characteristic sequence yields a single
generator in the unital convention. See the proof of Proposition~6.4
in the preprint version of \cite{GK24}. With an excess budget, the
first piece can be large. The next graded piece provides the generator
at the preceding budget.

\begin{proposition}[Maximal growth]\label{prop:end}
If \(M(B+1)=r^{B+1}\) for an integer \(B\ge0\), then \(M(B)=r^B\)
and \(k(B)=1\). Consequently, if \(\sigma=\log_2 r\), then \(k(B)=1\)
at every budget.
\end{proposition}
\begin{proof}
Take a graded maximizer at \(B+1\). A nonzero top word has
\(r^{B+1}\) leaves and height at most \(B+1\), so every internal
vertex has \(r\) children and all leaves have depth \(B+1\).
A single path visits degrees \(r,r^2,\ldots,r^{B+1}\). These already
exhaust the excess. Each of the indicated pieces is a line, and
there are no other pieces above degree one.

Generate a subalgebra by \(G_r\). Its excess is at most \(B\).
Collapsing the bottom level of the top word gives a nonzero word
on \(G_r\) with \(r^B\) inputs. All shorter words on that line
have original degree less than \(r^{B+1}\), so they cannot span
this value. The height bound gives equality at budget \(B\).
Finally, when \(\sigma=\log_2 r\), Lemma~\ref{lem:cut} and
\(F(t)\le t\log_2 r\) force \(M(t)=r^t\) for every \(t\ge1\).
\end{proof}

\Needspace{37\baselineskip}
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.
\medskip
\pdfbookmark[1]{References}{bibliography}

\end{document}